\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
\fi
\usepackage{booktabs,array,enumitem,microtype,needspace}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{vextenddouble}{2016}
\fi

\usepackage{tikz}
\definecolor{deep}{RGB}{18,78,95}
\definecolor{accent}{RGB}{0,116,105}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Boundary testing for Lipschitz extensions}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Sharp Boundary Testing Bounds for Lipschitz Extensions on Finite Graphs},
  pdfkeywords={Lipschitz extension, Helly dimension, Banach spaces, circuits, boundary values}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent{\bfseries #1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}

\newcommand{\bh}{\overline h}
\newcommand{\ext}{\operatorname{ext}}

\newcommand{\spn}{\operatorname{span}}
\newcommand{\spt}{\operatorname{supp}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\E}{\mathbb E}
\newcommand{\cP}{\mathcal P}
\newcommand{\wstar}{weak$^*$}
\newcommand{\diam}{\operatorname{diam}}
\begin{document}
\title{Sharp Boundary Testing Bounds for\\Lipschitz Extensions on Finite Graphs}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
How many prescribed values witness the failure of a $1$-Lipschitz extension on a finite weighted graph with $q$ free vertices? Releasing a value keeps its vertex and all edges. Let $m$ be the worst number needed for one free vertex. Among real normed spaces of dimension $d\ge m-1$ with this $m$, the worst number for at most $q$ free vertices has order $\min\{dq,q^{r(m)}\}$, with constants depending only on $m$. Here $r(2)=0$, $r(3)=1$, and $r(m)=\lfloor(m-2)/2\rfloor$ for $m\ge4$. Quadratic growth first occurs at $m=6$. A single equivalent norm on $c_0$, arbitrarily close to the supremum norm, can realize the full power $q^{r(m)}$. For general real Banach spaces we obtain the analogous polynomial upper bound for testing the infimum of extension constants by reducing a separating measure to finitely many directions.
\end{abstract}


\section{From one missing value to many}\label{s:intro}

A map given on the leaves of a weighted star extends to its center with Lipschitz constant one precisely when certain balls meet. The number of leaves needed to detect failure is a Helly number. What happens when several missing values constrain one another? If every obstruction at a single center can be seen on six leaves, can $q$ missing values force us to test quadratically many boundary values?

Yes. Six is the first such threshold. In the examples, one edge imposes many independent scalar equalities at once. The upper bound limits how often these equalities can interact across different groups of coordinates.

\subsection{Two testing numbers}
Let $Y$ be a nonzero real Banach space. Let $G=(V,E)$ be a finite undirected graph with positive edge lengths $\ell_e$, boundary $B\subseteq V$ and data $f:B\to Y$. Loops can be dropped and parallel edges replaced by a shortest one. Put $Q=V\setminus B$. For $S\subseteq B$ define
\begin{equation}\label{eq:stretch}
 L_S=\inf_{F:V\to Y,\ F|_S=f|_S}
             \max_{e=vw\in E}\frac{\|F(v)-F(w)\|}{\ell_e}.
\end{equation}
An empty maximum of edge ratios is zero. We call $S$ feasible if some such $F$ has all ratios at most one. Only the values on $B\setminus S$ are released. Their vertices and all edges stay in the graph. Throughout, $q$ is a positive integer and $|Q|\le q$ \emph{before} any release. Within each component, the edge bound is equivalent to being $1$-Lipschitz for the shortest-path metric.

The \emph{exact testing number} $h_Y(q)$ is the least nonnegative integer $h$ such that feasibility of all $S\subseteq B$ of size at most $h$ implies feasibility of $B$, uniformly over these data. The \emph{infimal testing number} $\bh_Y(q)$ is the least nonnegative integer $h$ such that always
\begin{equation}\label{eq:inf}
                     L_B=\max_{S\subseteq B,\ |S|\le h}L_S .
\end{equation}
Either number is infinite if there is no finite bound. Scaling applies the exact test at every positive bound. Applying it just above the right side of \eqref{eq:inf} gives
\[
                   2\le\bh_Y(q)\le h_Y(q).
\]
The lower bound follows from one edge with two prescribed endpoints. In finite dimensions the two numbers agree. Indeed, on every component with a retained value, paths from that value bound a minimizing sequence, and elsewhere one can use zero.

For $Y=\R$, prescribe $0$ and $3$ on the endpoints of a two-edge path with unit lengths. If the middle vertex is free, the infimum is $3/2$. Adding a prescribed value of $1$ at the middle vertex raises the infimum to $2$. Releasing that middle value restores the infimum $3/2$. Deleting its vertex would disconnect the endpoints and give zero.

\lead{Reduction to stars}
Suppose $Q=\{v\}$ and let $N$ be its neighbors. Write $L_T^\star$ for the test on the star at $v$ with just $T\subseteq N$ prescribed. Then
\[
 L_B=\max\left\{L_N^\star,\ \max_{uw\in E,\ u,w\in B}
                   \frac{\|f(u)-f(w)\|}{\ell_{uw}}\right\},
 \qquad L_S\ge L^\star_{S\cap N}.
\]
Indeed, the full problem imposes only the star constraints and fixed costs on boundary edges. On a partial test the restriction of any extension still obeys all star inequalities. The same implications hold for feasibility. Thus pairs handle all boundary edges, and testing on stars suffices to determine both one-vertex numbers. On the star alone, every released leaf can take the center value. Testing the remaining leaves asks whether the corresponding balls meet.

\subsection{Results}
For integers $m\ge2$ define
\begin{equation}\label{eq:rate}
 r(2)=0,\qquad r(3)=1,\qquad
 r(m)=\left\lfloor\frac{m-2}{2}\right\rfloor\quad(m\ge4).
\end{equation}
For a positive integer $d$, put $H_{m,d}(q)=\sup\{h_Y(q):\dim Y=d,\ h_Y(1)=m\}$. We write $\asymp_m$ for two-sided bounds by positive constant multiples depending only on $m$.

\begin{theorem}[Sharp order in two parameters]\label{th:sharp}
The admissible finite dimensions are precisely $d\ge m-1$. For all these dimensions and all $q\ge1$,
\begin{equation}\label{eq:sharp}
           H_{m,d}(q)\asymp_m\min\{dq,q^{r(m)}\}.
\end{equation}
The same order holds if the supremum is restricted to norms on $\R^d$ between $\|\cdot\|_\infty$ and $(1+\epsilon)\|\cdot\|_\infty$, for any $\epsilon>0$, uniformly in $\epsilon$.
\end{theorem}

\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
One-vertex number $m$ & $2$ & $3,4,5$ & $6,7$ & $8,9$ & $10,11$\\
\midrule
Order with unrestricted dimension & $1$ & $q$ & $q^2$ & $q^3$ & $q^4$\\
Dimension needed for this order & $1$ & $1$ & $q$ & $q^2$ & $q^3$\\
\bottomrule
\end{tabular}
\end{center}
The entries are orders of growth. For $m=2$ the exact number is two. A $1$ in the last row means bounded dimension for fixed $m$. At $m=8$, bounded, linear and quadratic dimensions allow linear, quadratic and cubic growth, respectively. Fixed finite dimension permits at most linear growth.

\begin{theorem}[Uniform estimates]\label{th:uniform}
Let $m=\bh_Y(1)<\infty$. Then
\begin{equation}\label{eq:uniform}
 (m-2)q+2\ \le\ \bh_Y(q)\
       \le\ 2\prod_{j=0}^{r(m)-1}\big((m-1-2j)q+1\big).
\end{equation}
If $m=2$, then $h_Y(q)=2$. If $m=3$, then $\bh_Y(q)=q+2$. If there is a norm-one projection from $Y^{**}$ onto the canonical copy of $Y$, all the infima are attained and $h_Y(q)=\bh_Y(q)$.
\end{theorem}

\begin{theorem}[A fixed target]\label{th:fixed}
For each $m\ge2$ and $\epsilon>0$, there is a norm on $c_0$ with
\[
 \|x\|_\infty\le\|x\|\le(1+\epsilon)\|x\|_\infty,\qquad
 h_Y(1)=m,\qquad h_Y(q)=\bh_Y(q)\asymp_m q^{r(m)}
\]
for the resulting space $Y$. The constants are independent of $\epsilon$. The same conclusions hold for a dual norm on $\ell_\infty$. If $m\ge3$, any integer exponent between $1$ and $r(m)$ can be realized with the same $m$ by choosing the norm accordingly.
\end{theorem}

\subsection{Prior results and the proof}
The estimates in Theorem~\ref{th:uniform} concern $\bh_Y$ in general. A solution at every bound above the infimum need not give a solution at the infimum. The fixed examples in Theorem~\ref{th:fixed} have attainment, including the $c_0$ examples.

For a finite-dimensional unit ball $K$, $h_Y(1)$ is one plus the Helly dimension of $K$ in the convention of B\'ar\'any and Kincses~\cite[Theorem~2.4]{bk}. Their characterization uses minimal positive dependences of extreme points of the polar body. For Banach spaces the star problem is part of the ball-intersection theory of Lima~\cite{lima,lima43}. In particular, $\bh_Y(1)\le m$ is the almost $n.m$ intersection property for every $n>m$. In one direction enlarge the radii slightly to make every tested intersection actual. In the other, take the limit of the enlarged bounds. With finitely many positive radii these two forms of enlargement are equivalent. If a radius is zero, pairwise intersection already suffices. The zero-sum characterization used below is due to Lima, as recalled in the introduction of Lima and Roy~\cite{lr}.

The weighted objective \eqref{eq:stretch} is also a multifacility minimax location problem. Wanka and Wilfer~\cite{ww} study duality and optimality for such problems. Here we count how many prescribed sites a dual obstruction needs. Basso~\cite{basso} bounds the loss of Lipschitz constant when adding finitely many points. Fefferman and Shvartsman~\cite{fs} prove finiteness principles for selections of convex sets of bounded affine dimension, allowing a controlled increase in the Lipschitz constant. Our constraints at a free vertex allow the whole target. We keep the optimal constant and count free vertices separately from the size of a boundary test.

The upper bound uses the longest-circuit contraction argument of Seymour, recorded by Ding, Oporowski and Oxley~\cite[(3.4)]{doo}. Related depth bounds appear in Kardo\v{s} et al.~\cite{kklm} and DeVos, Kwon and Oum~\cite[Theorems~5.5 and~5.7]{dko}. Seymour's theorem bounds circuit length after contraction by $c-1$ when the original maximum is $c$. For real vector families Lemma~\ref{lem:contract} gives a bound sensitive to parity. At $c=5$ the new bound is two. Consequently only one-dimensional components remain, and each of their obstructions costs at most two boundary values regardless of $q$. This is the step that separates five from six.

Sections~\ref{s:dual} and~\ref{s:finite} prove the lower estimate in \eqref{eq:uniform} and the upper bound for finite-dimensional targets. Sections~\ref{s:construction} and~\ref{s:sharp} give the examples and finish Theorems~\ref{th:sharp} and~\ref{th:fixed}. The proof for general targets is in Sections~\ref{s:measure} and~\ref{s:integration}. The final section explains why a bound on finite circuits alone would be insufficient.

\section{Dual witnesses and the linear lower bound}\label{s:dual}

Orient every edge. Write $\sigma_{ve}$ for $1$ at its tail, $-1$ at its head and $0$ elsewhere. For a family $g=(g_e)_{e\in E}$ of elements of $Y^*$ put $(\dv g)_v=\sum_e\sigma_{ve}g_e$. Define
\[
 P_G=\left\{g:\ (\dv g)|_Q=0,\quad \sum_e\ell_e\|g_e\|\le1\right\},
 \qquad K_G=\{(\dv g)|_B:g\in P_G\}.
\]
By Banach--Alaoglu, lower semicontinuity of the norm and continuity of the finite incidence sums, both sets are compact and convex in the product \wstar{} topology.

\begin{lemma}[Boundary support]\label{lem:dual}
For a fixed graph, lengths and boundary, \eqref{eq:inf} holds for every $f$ if and only if every extreme point of $K_G$ has at most $h$ nonzero entries.
\end{lemma}
\begin{proof}
With the weighted maximum norm from \eqref{eq:stretch} on $Y^E$, $L_S$ is the distance of the edge differences of any extension of $f$ to the subspace of differences of maps vanishing on $S$. By Hahn--Banach and summation over vertices,
\begin{equation}\label{eq:support}
 L_S=\max_{\xi\in K_G,\ \spt\xi\subseteq S}\sum_{b\in B}\xi_b(f(b)).
\end{equation}
Indeed, annihilating the subspace requires conservation also at every released vertex. The convex hull of the finitely many indicated compact convex sections for $|S|\le h$ is compact, as an image of their product times a simplex. Equality of support functions for all $f$ means this hull is $K_G$. The assertion follows by extremality in one direction and by Krein--Milman in the other.
\end{proof}

\subsection{What one vertex determines}
Use the zero-sum balls
\[
 P_N=\{(g_1,\ldots,g_N)\in(Y^*)^N:\ \textstyle\sum_i g_i=0,\
                                          \sum_i\|g_i\|\le1\}.
\]
For a star of unit lengths oriented from the leaves to the center, $K_G=P_N$. The equivalence of (i) and (ii) below is Lima's criterion~\cite{lima,lr}. We include the proof because the equality of norms in each column of (iii) will be used for marked measures.

\begin{lemma}[Star decomposition]\label{lem:star}
For $m\ge2$, the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $\bh_Y(1)\le m$.
\item Every extreme point of every $P_N$ has support size at most $m$.
\item Every finite tuple with $\sum_i g_i=0$ admits a finite decomposition
\begin{equation}\label{eq:rows}
 g_i=\sum_a g_{ai},\qquad \sum_i g_{ai}=0,\qquad
 |\{i:g_{ai}\ne0\}|\le m,\qquad \sum_a\|g_{ai}\|=\|g_i\|.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Lemma~\ref{lem:dual} gives (ii) from (i). Under (ii), the compact convex hull argument of that lemma gives an actual finite convex combination of sparse tuples for every point of $P_N$. Normalize a nonzero tuple by its total norm and absorb the convex coefficients and the normalization into the rows. Summing the triangle inequalities over the columns shows that equality holds in each. This proves (iii), including the trivial zero case. Conversely, with radii $\ell_i$, the weighted masses $\sum_i\ell_i\|g_{ai}\|$ of the rows sum to the original weighted mass. Normalize each nonzero row by its mass. This represents the weighted star ball as a convex hull of its sparse sections, using zero for any unused mass. Apply \eqref{eq:support} and the reduction to stars.
\end{proof}

Let $D=\ext B_{Y^*}$. A \emph{circuit} is a minimally linearly dependent family. We retain labels when vectors coincide. In $D$ itself an antipodal pair counts as a circuit of size two.

\begin{proposition}[Extreme directions]\label{prop:star}
If $m=\bh_Y(1)<\infty$, then
\begin{equation}\label{eq:circ}
                m=\max\{|C|:C\text{ is a circuit in }D\}.
\end{equation}
No separability hypothesis is needed.
\end{proposition}
\begin{proof}
A circuit relation gives a zero-sum tuple by incorporating the coefficients into its columns. In \eqref{eq:rows} a nonzero multiple of an extreme point can split only along its own nonnegative ray, by the norm equalities. Any nonzero row must use the entire circuit. This proves the upper bound on circuit size.

By Lemma~\ref{lem:star}, some extreme tuple has exactly $m$ nonzero entries when $m>2$, since otherwise the star bound would hold with $m-1$. For $m=2$, the tuple $(\phi/2,-\phi/2)$ for $\phi\in D$ is extreme in $P_2$ since $P_2$ is a scaled copy of the dual ball. Delete zero entries and write the resulting extreme point of $P_m$ as $g$. Its total norm is one. We give the splitting argument, related to Lima and Roy~\cite[Proposition~2.1]{lr}, to explain the importance of maximal support.

If $g_i/\|g_i\|$ is not extreme, split $g_i$ into two noncollinear summands with additive norms. Merging these two positions defines a linear map $P_{m+1}\to P_m$. The inverse image of $g$ in $P_{m+1}$ is a nonempty compact face. Every extreme point of this face has support at most $m$. Hence one of the two split entries vanishes, and the other equals $g_i$. Krein--Milman puts the whole face in the segment between these two choices, contradicting the split.

Write $g_i=t_i\phi_i$ with $\phi_i\in D$, $t_i>0$. If the relation space on the $\phi_i$ had dimension at least two, it would contain a nonzero vector of coefficient sum zero. Perturbing the weights in both directions by a small multiple of it would contradict extremality in $P_m$. Thus the relation is unique up to scale and uses every index. For $m>2$ the directions are necessarily distinct.
\end{proof}

\subsection{A tree forcing many boundary values}
\begin{proposition}\label{prop:linear}
If $m=\bh_Y(1)<\infty$, then $\bh_Y(q)\ge(m-2)q+2$.
\end{proposition}
\begin{proof}
Choose an extreme tuple $g\in P_m$ of full support as above. Take a path of $q$ free vertices and attach leaves to make each free degree $m$. Color the edges with $m$ colors, each appearing once at each free vertex. One can alternate two colors on the path and use the missing colors on the leaves. Orient the tree from one bipartition class to the other and give each edge unit length. Place $g_i$ on each edge of color $i$. This flow balances at each free vertex. Divide by the total mass $M=\sum_e\|g_{\mathrm{color}(e)}\|$ to get $p\in P_G$.

Suppose $p=(p^++p^-)/2$ with $p^\pm\in P_G$. The norm budget is saturated, so the triangle inequality is an equality on every edge. At a free vertex, list the incident vectors by color. Each list for $p^\pm$ has sum zero since all its incidence signs agree. Let $p_v^\pm$ denote these lists, with masses $\alpha_v^\pm=\sum_{e\ni v}\|p_e^\pm\|$. Then
\[
 \alpha_v^++\alpha_v^-=\frac{2}{M},\qquad
 g=\sum_{\tau\in\{+,-\}:\,\alpha_v^\tau>0}
       \frac{M\alpha_v^\tau}{2}\,\frac{p_v^\tau}{\alpha_v^\tau}.
\]
Extremality gives $p_v^\tau=\alpha_v^\tau g$, also for a zero list. At adjacent free vertices the common edge has the same color $i$ and $g_i\ne0$, forcing their factors to agree for each sign. Thus both flows are proportional to $p$. The unit budget and their average force equality.

On a tree the boundary divergence determines a balanced flow uniquely, as is seen by successively removing leaves from the difference of two flows. Hence $p$ gives an extreme point of $K_G$. All $mq-2(q-1)$ leaves have nonzero divergence. Apply Lemma~\ref{lem:dual}.
\end{proof}

\lead{Attainment and the endpoint two}
If a norm-one projection $Y^{**}\to Y$ exists, take a bounded minimizing sequence as in Section~\ref{s:intro}. A subnet converges vertexwise in the \wstar{} topology of $Y^{**}$, and lower semicontinuity gives an optimum there. Project back. This applies in particular to dual spaces.

If $\bh_Y(1)=2$, a finite family of pairwise intersecting balls of positive radii has a common point up to any additive error. Choose $z_n$ with error $\epsilon_n=2^{-n}$. At the next step adjoin the ball of center $z_n$ and radius $\epsilon_n$. The enlarged family still intersects pairwise, so $z_{n+1}$ can be chosen with error $\epsilon_{n+1}$ and $\|z_{n+1}-z_n\|\le\epsilon_n+\epsilon_{n+1}$. Its limit solves the original problem. Now pair tests on a graph imply the boundary is nonexpansive for shortest-path distance on each component. Add one vertex at a time using balls with these distances as radii. The triangle inequality ensures pairwise intersection, and components without boundary take a constant value. This proves $h_Y(q)=2$.

\section{How circuit length controls the number of tests}\label{s:finite}

We first work with finitely many directions. This part will be used again for Banach spaces. In a labeled vector family, declare two labels equivalent if they coincide or they can be linked by a finite chain of intersecting circuits. The resulting equivalence classes, including singletons, are its \emph{components}. Their algebraic spans form a direct sum. Indeed, a finite relation is a sum of relations on circuits by successively canceling a coefficient on a dependent support. Call a family with one component connected.

\subsection{Contracting a longest circuit}
We keep track of the sizes in the longest-circuit argument of Seymour~\cite{doo,dko}. In a vector family, contraction by a set of vectors means passage to the quotient by their span, followed here by removal of zero images.

\begin{lemma}\label{lem:contract}
In a connected family of nonzero real vectors let $C$ be a longest circuit, of length $c\ge3$. Every circuit in the contraction by $C$ has length at most
\begin{equation}\label{eq:drop}
 b(c)=\max\{\lfloor c/2\rfloor,\,2\lfloor c/2\rfloor-2\}.
\end{equation}
This holds also for infinite families with bounded circuit lengths.
\end{lemma}
\begin{proof}
It suffices to prove the finite case. Connect each label of a given quotient circuit to $C$ by a finite chain of circuits and take the union with $C$. This finite family is connected and $C$ remains longest.

Write $U=\spn C$. Any nonzero $u\in U$ can be represented on an independent subset of $C$ of size at least $\lceil c/2\rceil$, with every coefficient nonzero. Indeed, divide the coefficients of a representation by those of the unique circuit relation. The ratios have at least two distinct values. Subtract a multiple of the relation to cancel exactly the least frequent value. Between one and $\lfloor c/2\rfloor$ entries disappear.

Let $D'$ be a quotient circuit of length $a$, and lift its relation to a combination of the original vectors with sum $u\in U$. If $u\ne0$, append the independent representation just given. This produces a circuit, since the quotient relation is unique and the appended set independent. Hence $a+\lceil c/2\rceil\le c$.

Suppose $u=0$. The lifted family $D'$ is itself a circuit, and $W=\spn D'$ intersects $U$ trivially, by uniqueness of the quotient relation. Delete one vector from each circuit and extend the resulting bases of $U,W$ to a basis of the family. Form the bipartite graph joining each nonbasis vector to the basis vectors with nonzero coefficients in its expansion. It is connected, since different graph components would have spans in direct sum. Take a shortest path between the two distinguished basis sets,
\[
                 e_0,f_1,e_1,\ldots,f_p,e_p .
\]
Only $f_1$ meets the first basis set and only $f_p$ meets the second. Each $f_i$ uses just its two neighbors among the displayed basis vertices. The deleted circuit members, supported within their respective basis sets, cannot occur on this path.

Combine the $f_i$ to cancel $e_1,\ldots,e_{p-1}$. All coefficients are nonzero and determined up to scale. Let $A$ consist of the $f_i$ and the basis vectors outside $U+W$ whose coefficients remain nonzero. Moving the latter terms to the left gives a combination on $A$ equal to $u'+w'$, with $0\ne u'\in U$ and $0\ne w'\in W$ by the endpoint coefficients. The combination on $A$ is the unique relation modulo $U+W$ up to scale. Cancellation at the internal path vertices fixes the ratios, and the remaining basis coefficients are then forced. Represent $u',w'$ independently on the two circuits as above. In any relation on the resulting union, reduction modulo $U+W$ first fixes the coefficients on $A$ up to scale, including when $p=1$. Since $U\cap W=\{0\}$, both independent representations are then forced. The resulting relation has full support, so the union is a circuit and
\[
                  c\ge 1+\lceil c/2\rceil+\lceil a/2\rceil .
\]
This gives $a\le2\lfloor c/2\rfloor-2$, as required.
\end{proof}

In particular $b(3)=1$, $b(4)=b(5)=2$. A connected family of rank at least two contains a circuit of length at least three, since parallel pairs only connect vectors on one line. If its longest circuit has length three, its rank is exactly two. Otherwise the nonzero quotient vectors would be independent and their lifts would split off from $U$. Compare Lima's structure result for the $4.3$ intersection property~\cite{lima43}.

\lead{Sharpness of the contraction estimate}
For $c\ge4$ take two circuits of sizes $c$ and $a=2\lfloor c/2\rfloor-2$ in independent spans. In each, use the standard basis and the negative of its sum. For $a=2$ this is an antipodal pair. Form one extra vector by adding $\lfloor c/2\rfloor$ basis vectors of the first and $a/2$ of the second. A minimal representation of either part on its circuit uses the chosen set or its complement, since the unique relation has all coefficients one. Thus any circuit containing the new vector has length at most
\[
                     1+\lceil c/2\rceil+a/2=c .
\]
The extra vector joins the two circuits into a connected family. Contracting the first leaves the second circuit intact, giving equality in \eqref{eq:drop}.

\subsection{Eliminating the free coordinates}
For a finite family $D_0\subset D$, impose the scalar constraints
\begin{equation}\label{eq:finite}
           |\phi(F(v)-F(w))|\le\ell_e\qquad(e=vw,\ \phi\in D_0).
\end{equation}
At a free vertex the unknown can be an arbitrary linear evaluation on $\spn D_0$. Every such evaluation is realized in $Y$, since a finite independent family in $Y^*$ maps $Y$ onto its full coordinate space.

\begin{lemma}[Finite witnesses]\label{lem:witness}
Suppose all circuits of $D_0$ have length at most $m$. If \eqref{eq:finite} is infeasible, a subsystem involving at most
\[
                    A_m(q)=2\prod_{j=0}^{r(m)-1}((m-1-2j)q+1)
\]
boundary vertices is infeasible. For $m=3$ one may use $q+2$. If the rank is at most $d\ge1$, one may also use $(d-1)q+2$. The subsystem remains infeasible when all lengths are multiplied by $1+\eta$ for sufficiently small $\eta>0$.
\end{lemma}
\begin{proof}
A violated boundary edge needs two values. Discard the other boundary edges. Every remaining inequality mentions at most one boundary value. Tag each inequality with its original row index and the boundary vertex it uses, if any. Each derived inequality inherits the union of the tags of its inputs, even when coefficients cancel. The counts below concern distinct inherited vertices. Retaining their values keeps all the tagged original rows in force.

\lead{Dimension bound}
Take a minimal infeasible subsystem. If it involves $t$ original free vertices, it contains at most $dt+1$ inequalities by Helly's theorem~\cite{helly}. The graph on those free vertices formed by its internal edges is connected. Otherwise the separate sets of variables can be solved independently, contrary to minimality. At least $t-1$ inequalities thus use no boundary value. This proves $(d-1)t+2\le(d-1)q+2$. We may work one component of $D_0$ at a time, since the spans form a direct sum. When $m=3$ each component has rank at most two, giving $q+2$.

\lead{Coordinate blocks}
Within each component of rank at least two, put a basis of a longest circuit into one block. Contract its span and repeat in each remaining component. A rank-one component gives one terminal coordinate. Lifting the chosen bases produces a basis of the full span. Each original direction uses only blocks on one descending chain, because the components at each quotient step have independent spans.

There are at most $r(m)$ nonterminal blocks on any chain. Indeed, \eqref{eq:drop} leaves at most parallel pairs when $c=3,4,5$, and for $c\ge6$ it reduces $r(c)$ by at least one. Since it reduces $c$ by at least two, a nonterminal block at depth $j$, starting at zero, has rank at most $m-1-2j$.

\lead{The terminal step}
Keep ancestor variables fixed. Each inequality involving a rank-one terminal coordinate, after division by a nonzero scalar and choice of orientation, is a difference constraint $z_v-z_w\le a$, where $a$ is affine in the ancestor variables and the given data. Replace a prescribed endpoint by one common zero vertex, moving its value into $a$. Feasibility requires and suffices that every directed simple cycle have nonnegative total length. Necessity follows by summation. For sufficiency take shortest-path potentials from a new source with zero-length arcs to all vertices, then shift the potentials to fix the zero vertex. A simple cycle uses at most two arcs incident to that vertex. Thus each resulting inequality involves at most two boundary values, even for parallel arcs.

\lead{The remaining blocks}
Eliminating $p$ real variables from finitely many affine inequalities requires only nonnegative combinations of at most $p+1$ inequalities at a time. Indeed, for $Az\le b$ use Farkas' lemma and the vertices of
\[
            \{\lambda\ge0:A^\top\lambda=0,\quad \textstyle\sum_i\lambda_i=1\}.
\]
Larger supports admit a two-sided perturbation. An empty polytope imposes no condition. Eliminate from the bottom up. Each new inequality uses only ancestor blocks. At depth $j$ the count of original boundary values in a single inequality increases by at most the factor $(m-1-2j)q+1$. This also covers chains ending without a rank-one block. A final false constant inequality proves the stated bound.

In each case the finite infeasible subsystem has a strict Farkas contradiction. The same multipliers still give a contradiction after a sufficiently small increase of all lengths.
\end{proof}

\begin{corollary}\label{cor:fd}
In finite dimension $d$,
\[
 (m-2)q+2\le h_Y(q)\le \min\{(d-1)q+2,A_m(q)\},\qquad m=h_Y(1).
\]
For $m=3$ or $d=m-1$ equality holds on the left.
\end{corollary}
\begin{proof}
The number $m$ is finite by Helly's theorem on balls. The set $D$ norms $Y$ by Krein--Milman. For an infeasible problem take a basis from $D$ and first impose its inequalities. In each component meeting the boundary these bound all free values by following paths. Fix zero in the other components. Compactness gives an infeasible finite family of directions. Apply Proposition~\ref{prop:star} and Lemma~\ref{lem:witness}. Releasing boundary values outside the subsystem leaves its inequalities intact. The lower estimate is Proposition~\ref{prop:linear}. When $d=m-1$ the dimension bound coincides with it.
\end{proof}

\section{A construction with many necessary boundary values}\label{s:construction}

The lower bound needs many boundary values but few free vertices. We obtain this by making several independent coordinate constraints tight on the same edge, so that whole levels of a branching construction can share vertices. We use two different graphs. A tree of \emph{coordinates} defines a norm. A separate \emph{extension graph} carries the prescribed data. Only free vertices of the latter are charged to $q$.

\subsection{Coordinate trees}
Fix $1<L<2$. For a finite tree $T$ with at least two vertices put
\begin{equation}\label{eq:tnorm}
 \|x\|_T=\max\left\{\max_{a\in V(T)}|x_a|,\ 
                L^{-1}\max_{ab\in E(T)}|x_a-x_b|\right\},
 \qquad Y_T=(\R^{V(T)},\|\cdot\|_T).
\end{equation}
Adjoin a vertex $*$ with $x_*=0$, connected to every vertex by an edge of length one. In this augmented graph $T^+$ the tree edges have length $L$. Write $(a,b)$ for the functional $x_a-x_b$, and $l_{ab}$ for the coordinate edge length.

The extreme points of the dual ball are exactly the oriented differences divided by their lengths. Indeed, their convex hull is the polar of the unit ball. A single nonzero coordinate of absolute value one exposes a signed coordinate, and the values $L/2,-L/2$ on adjacent coordinates, with zero elsewhere, expose the corresponding normalized difference. Up to opposite pairs, circuits of the differences are simple cycles. A cycle gives a relation by summing around it, while a forest is independent by successive removal of leaves distinct from $*$. Each cycle passes through $*$. Proposition~\ref{prop:star} thus gives
\begin{equation}\label{eq:diam}
                  h_{Y_T}(1)=2+\diam T
\end{equation}
with diameter in numbers of tree edges.

For $s,n\ge2$, let $T_{s,n}$ have a root, $s-1$ levels of branching into $n$ private children per parent, then a single private child at each last parent. Write $Y_{s,n}=Y_{T_{s,n}}$. We have
\begin{equation}\label{eq:tree}
 \dim Y_{s,n}=\sum_{i=0}^{s-1} n^i+n^{s-1}\le3n^{s-1},
 \qquad h_{Y_{s,n}}(1)=2s+2.
\end{equation}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm, line cap=round,line join=round, font=\small]
\coordinate (b) at (0,1.55);
\coordinate (a) at (0,-1.65);
\foreach \i/\x in {1/-2.4,2/0,3/2.4}{
  \coordinate (b\i) at (\x,.63);
  \coordinate (c\i) at (\x,-.55);
  \draw[black!38,densely dotted] (a)--(c\i);
  \ifnum\i=2
   \draw[black!38,densely dotted] (a) to[bend right=31] (b\i);
  \else
   \draw[black!38,densely dotted] (a)--(b\i);
  \fi
  \draw[deep] (b)--(b\i)--(c\i);
}
\draw[black!38,densely dotted] (a) .. controls (-4.7,-1.2) and (-4.7,1.55) .. (b);
\draw[accent,line width=1.35pt] (a)--(c1)--(b1)--(b)--(b3)--(c3)--(a);
\foreach \i in {1,2,3}{
  \fill[deep] (b\i) circle(2pt) node[right=2pt] {$b_{\i}$};
  \fill[deep] (c\i) circle(2pt) node[right=2pt] {$c_{\i}$};
}
\fill[deep] (b) circle(2pt) node[above] {$b$};
\fill[deep] (a) circle(2pt) node[below] {$*$};
\end{tikzpicture}

\parbox{.88\linewidth}{\small\textbf{Figure 1.} The coordinate graph $T_{2,3}^+$. The highlighted six-cycle consists of a longest tree path closed through the zero coordinate. Only marked points are vertices.}
\end{center}

\begin{proposition}[Branching lower bound]\label{prop:branch}
For every $s,n\ge2$ and $t\ge1$ there is a witness in $Y_{s,n}$ with
\begin{equation}\label{eq:counts}
 \begin{split}
  q_0&=4n(s-1)-1+t\quad\text{free vertices},\\
  N&=4\sum_{j=1}^{s-1}n^j+n^{s-1}(t+1)\quad\text{boundary leaves}.
 \end{split}
\end{equation}
Its full infimum is one and every proper subset of its boundary has infimum strictly less than one. In particular $h_{Y_{s,n}}(q_0)\ge N$.
\end{proposition}

\subsection{A test for necessity of every leaf}
First assign a map $F$ on the entire extension graph. Take each length $\ell_e$ equal to the norm of the assigned difference, which will be positive. Only the leaves are prescribed. On an oriented edge $e=vw$ call a coordinate difference $\phi=(a,b)$ active if
\[
                \phi(F(v)-F(w))=l_{ab}\ell_e .
\]
We use the unnormalized functional $\phi$ here, with its length on the right. Give each active occurrence an independent multiplier $\lambda_{e,\phi}$. It contributes $\lambda_{e,\phi}\phi$ at $v$ and its negative at $w$. We require the contributions to sum to zero at each free vertex.

\begin{lemma}\label{lem:leaves}
Suppose every leaf edge has only one active direction, and the nonnegative solutions to the balance equations are the multiples of one strictly positive vector. Then the full infimum equals one and releasing any leaf makes it strictly smaller.
\end{lemma}
\begin{proof}
Sum the active equalities with these positive weights. Balance makes the sum depend only on prescribed values. Any strict shortening of all edges would reduce this sum.

Release one leaf. Seek a perturbation vanishing at the other leaves that makes the first variation of every active linear inequality strictly negative. If this is impossible, separation of a linear subspace from the open negative orthant gives nonzero nonnegative multipliers balancing also at the released leaf. Its single multiplier must vanish, a contradiction. A sufficiently small positive step in the perturbation preserves the strict inequalities at inactive directions and shortens every edge.
\end{proof}

\lead{A four-leaf example}
Take a tree with two coordinates $b,u$ and $L=3/2$. Join two free vertices $v,w$ with images $(0,0)$ and $(-3/4,3/4)$. At $v$ prescribe two leaves at $(1,0)$ and $(0,-1)$. At $w$ prescribe two leaves at $F(w)-(1,0)$ and $F(w)+(0,1)$. Every edge has length one. The active directions viewed from $v$ are $(*,b),(b,u),(u,*)$, and those at $w$ are their reverses. Balance identifies the three multipliers on each side. The shared edge makes all five equal. Thus two free vertices can require four prescribed values even though \eqref{eq:diam} gives a one-vertex number of three.

\lead{Simultaneous constraints}
At a free vertex the signed occurrences will form directed simple cycles in $T^+$, disjoint except possibly for $*$. Each cycle forces equality of all its multipliers by balance at its ordinary coordinates. Sharing occurrences along edges of the extension graph propagates these equalities.

Two types of lists are easy to realize on one edge. Signed coordinate functionals from a single level are realized by entries $\pm1$ and zeros elsewhere. Oriented tree edges from distinct parents of one level to one child each are realized by placing $L/2,-L/2$ on their ordered endpoints. Signs can be chosen independently. There are no other active directions, by $1<L<2$ and the absence of tree edges between distinct selected pairs.

\subsection{A path between arbitrary prescribed endpoints}
For each of several distinct parents $b$ at one level, select one child $u$ and set
\[
                       A=(*,u),\quad B'=(*,b),\quad C=(u,b).
\]
The three directions may be reversed together independently for each pair. We want to carry several multipliers between distinct vertices whose images are already fixed.

\begin{lemma}[Four edges]\label{lem:path}
A path of four edges with three new free vertices can have exactly the respective active lists $A,B',C,-A$, simultaneously for all selected pairs. Adding one leaf per pair at each intermediate vertex makes all four multipliers equal for that pair and imposes no relation between different pairs.
\end{lemma}
\begin{proof}
Before sign reversal, use the following four differences in coordinates $(b,u)$, with zeros outside the selected pairs.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Segment & 1 & 2 & 3 & 4\\
\midrule
Difference & $(0,-5)$ & $(-1,0)$ & $(-L/2,L/2)$ & $(1+L/2,5-L/2)$\\
Active direction & $A$ & $B'$ & $C$ & $-A$\\
Norm & $5$ & $1$ & $1$ & $5-L/2$\\
\bottomrule
\end{tabular}
\end{center}
They sum to zero. In the last column the child coordinate is strictly larger than the positive parent coordinate, and the absolute difference across any adjacent pair divided by $L$ is strictly smaller than the child value. This remains true after multiplying each pair by its chosen sign, since different pairs have no tree edge between them.

Let $z$ be the desired difference between the first and last images. Scale all four differences by $K>\|z\|_\infty/(L-1)$. Add the part of $z$ outside the selected child coordinates to the first segment and the rest to the second. Each addition is zero on the corresponding active coordinates. On the first two segments the active coordinate magnitudes are $5K$ and $K$, respectively. All other coordinates have magnitude at most $\|z\|_\infty<K$. Since the active coordinates on either segment are nonadjacent, every tree difference has magnitude at most $5K+\|z\|_\infty<5KL$ or $K+\|z\|_\infty<KL$, respectively. Thus the lists are unchanged and the four differences sum to $z$.

At an intermediate vertex the preceding direction is reversed. In order, complete the resulting paths to triangles with leaf directions $(b,u),(*,u),(*,b)$, with the corresponding sign reversal. The triangles for different pairs meet only at $*$. This gives exactly the claimed multiplier equalities.
\end{proof}

\subsection{Branching on shared vertices}
\begin{proof}[Proof of Proposition~\ref{prop:branch}]
At a branching level consider first a single parent $b$ with children $u_1,\ldots,u_n$. Put $P_i=(*,u_i,b)$, a path in the coordinate graph. The construction uses a chain $v_1,\ldots,v_{n-1}$ in the extension graph. At $v_i$ use the directed cycle $P_i$ followed by the reverse of $P_{i+1}$. For $1\le i\le n-2$ the tree edge of $P_{i+1}$ occurs with opposite signs at $v_i,v_{i+1}$, and serves as the active direction on their connecting edge.

At all levels after the first, prepend a vertex $v_0$ carrying the input $(*,b)$ followed by the reverse of $P_1$. Connect it to $v_1$ using the tree edge of $P_1$. Reverse all cycles for this parent if needed to match the input. The outputs are the first edge of $P_i$ at $v_i$ for $i<n$, and the reversed first edge of $P_n$ at $v_{n-1}$. In particular, if $\sigma_b$ is the chosen sign for the parent, the signs passed to $u_1,\ldots,u_{n-1}$ are $\sigma_b$, and the sign passed to $u_n$ is $-\sigma_b$. Attach one leaf for each occurrence left after assigning inputs, chain connections and outputs.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line width=.7pt,line cap=round]
\node[inner sep=2pt] (u) at (0,.9) {$v_1$};
\node[inner sep=2pt] (v) at (0,-.9) {$v_2$};
\node[inner sep=2pt] (z) at (6,0) {$z$};
\draw[deep] (u)--(v) node[midway,left] {$(b,u_2)$};
\foreach \source/\y/\i in {u/1.35/1,v/0/2,v/-1.35/3}{
\draw[accent] (\source)--(1.6,\y)--(3,\y)--(4.4,\y)--(z);
\foreach \x in {1.6,3,4.4}{\fill[accent] (\x,\y) circle(1.8pt);}
\node[above,deep] at (2.3,\y) {$u_{\i}$};
}
\end{tikzpicture}

\vspace{4pt}\parbox{.88\linewidth}{\small\textbf{Figure 2.} The first branching level for $n=3$. Each output has a four-edge path to the same next vertex $z$. Dots are new free vertices. The labels $u_i$ specify coordinates. Boundary leaves are omitted.}
\end{center}

\lead{Sharing the chain}
Carry out the same construction for all parents of the level on the very same chain. At each chain vertex their cycles meet only at $*$. For a fixed $i$, combine the $i$th outputs of all parents into a single list. Use Lemma~\ref{lem:path} to deliver this list to the first vertex $z$ of the next level. The last segment has direction $-A$, so its contribution at $z$ has direction $A$, as needed for the new input. There are just $n$ paths regardless of the number of parents. The paths have distinct internal vertices even when two start at $v_{n-1}$.

\lead{The last chain}
After $s-1$ branching levels there are $n^{s-1}$ inputs at the first of $t$ free vertices. For each input coordinate $b$ with private child $c$, use the triangle $(*,b,c,*)$ with orientation matching that input. At the next vertex reverse its orientation. Cycle the input edge through $*b,bc,c*,*b,\ldots$ along the chain. At each nonterminal vertex transmit on the next edge in this order and attach a leaf to the unused edge. At the last vertex attach leaves to both unused edges. Each connection list is of one of the two realizable types described above.

\lead{Realization and balance}
First fix an initial image on each chain independently and realize its connecting edges successively. Next insert all four-edge paths with these fixed endpoints, and finally set the images of the individual leaves. This order avoids any consistency requirement on prescribed differences around a cycle of the extension graph. Each chain vertex at the first level has one local cycle. Their shared edges force a common multiplier. The paths preserve it for every output, and all subsequent cycles receive an input already fixed. Thus every multiplier is the same. Conversely the all-ones vector balances at each free vertex.

\lead{Count}
The first level has $n-1$ chain vertices, later branching levels have $n$, and each level adds $3n$ path interiors. Each parent leaves $n$ unused occurrences on the chain. Indeed, at the first level this is $4(n-1)-2(n-2)-n$, and at later levels the extra triangle uses one input and two connection occurrences. The paths add $3n$ leaves per parent. The last chain supplies $t+1$ leaves per input. This gives \eqref{eq:counts}. Lemma~\ref{lem:leaves} applies. Let $\rho=\max_{S\subsetneq B} L_S<1$, using finiteness and monotonicity. Multiplying all lengths by any factor in $(\rho,1)$ gives an infeasible full test with every proper test feasible at bound one.
\end{proof}

\Needspace{10\baselineskip}\lead{A direct perturbation after releasing a leaf}
For this construction one can also write down the strict improvement. Put the $p$ active occurrences in columns. Each ordinary coordinate at a free vertex gives a row of the balance matrix. A nonzero row is a signed difference of two unit vectors because its coordinate belongs to exactly one local cycle. The graph joining the two columns in each such row is connected by the multiplier argument. Releasing a leaf makes an additional row $\pm e_r$ available for some column $r$.

Root a spanning tree of this graph at $r$. Choose the perturbation of the released coordinate so that its row contributes $-p$ at $r$. For each tree edge leading to a child with subtree size $k$, choose the free coordinate perturbation so its row contributes $-k$ at the child and $k$ at the parent. Set all other perturbations to zero. Summation gives $-1$ at every column. These sums are the derivatives of the active left sides. Every coordinate change has magnitude at most $p$, so a small positive multiple shortens all edges and fixes every retained leaf.

\section{Dimension and fixed targets}\label{s:sharp}

\begin{lemma}[Sums of finite-dimensional spaces]\label{lem:sums}
For a finite maximum-norm sum, a countable $c_0$-sum or a countable $\ell_\infty$-sum of nonzero finite-dimensional spaces $Y_i$, every infimum is attained and
\begin{equation}\label{eq:sums}
                   h_Y(q)=\bh_Y(q)=\sup_i h_{Y_i}(q).
\end{equation}
\end{lemma}
\begin{proof}
Each coordinate projection and the corresponding embedding are contractive. This gives the lower bound. For any given data let $a$ be the supremum of the coordinate infima, finite by taking all free values zero. Choose optimal extensions in each coordinate. On components meeting the boundary the lengths of paths to it bound all their values uniformly. Elsewhere use zero. This realizes $a$ in the maximum or $\ell_\infty$ norm.

For a $c_0$-sum and $a>0$, put every unprescribed value, including each released one, equal to zero in sufficiently late coordinates. All prescribed coordinates there have norm smaller than $a$ times half the shortest edge length, so the same bound holds. If $a=0$, the prescribed values agree within each component, and a constant on each component works. Edgeless graphs are immediate. These arguments apply to every retained set. Writing $L_{S,i}$ for a coordinate infimum gives $L_S=\sup_i L_{S,i}$. Taking the maximum over the finitely many tests commutes with this supremum. This proves the other inequality by \eqref{eq:inf}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sharp}]
Necessity of $d\ge m-1$ and the upper estimate follow from Corollary~\ref{cor:fd}. Choose $1<L<2$ with $2/L\le1+\epsilon$. Every norm \eqref{eq:tnorm} then lies within the stated bounds. For $m=2$ take only scalar coordinates. For $m\ge3$ the coordinate path on $m-1$ vertices gives a space $P$ with $h_P(1)=m$ by \eqref{eq:diam}. Adjoin scalar coordinates in maximum norm to use any extra dimension. The lower bound $(m-2)q+2$ suffices for $3\le m\le5$.

Let $s=r(m)\ge2$, set $k=s-1$ and put
\[
 n=\left\lfloor\min\left\{\frac{q}{8(s-1)},(d/6)^{1/(s-1)}\right\}\right\rfloor.
\]
If $n\ge2$, then $d\ge6\cdot 2^k\ge4k+8\ge2(m-1)$, since $m\in\{2k+4,2k+5\}$. Include both $P$ and $Y_{s,n}$ and fill the remaining dimension with scalars. The tree uses at most $3n^k\le d/2$ coordinates. Since $2s+2\le m$, the one-vertex number is exactly $m$, including odd $m$. Set $t=q-4n(s-1)+1\ge q/2$, so $q_0=q$. By Proposition~\ref{prop:branch} and the bound $\lfloor x\rfloor\ge x/2$ for $x\ge2$,
\[
 h_Y(q)\ge n^k(t+1)
 \ge \frac q2\min\left\{\frac{q^k}{(16k)^k},\frac{d}{6\cdot2^k}\right\}
 \ge \frac{q\min\{q^k,d\}}{2(16k)^k}.
\]
If $n<2$, then $q<16k$ or $d<6\cdot2^k$. In either case $\min\{q^k,d\}\le(16k)^k$, so the linear bound from $P$ and scalar coordinates gives the same final estimate. The constant is independent of $L$.
\end{proof}

\lead{The first quadratic case}
Choose $s=2$ and $t=4n+1$ in Proposition~\ref{prop:branch}. For $n\ge2$ one obtains
\[
 h_{Y_{2,n}}(1)=6,\qquad \dim Y_{2,n}=2n+1,\qquad
 h_{Y_{2,n}}(8n)\ge 4n^2+6n.
\]
At $n=8$ the graph needs all $304$ boundary values for $64$ free vertices. The general tree lower bound of Proposition~\ref{prop:linear} gives $258$. Throughout this family the one-vertex number stays fixed while the dimension grows linearly with the number of free vertices.

\begin{proof}[Proof of Theorem~\ref{th:fixed}]
Use the same $L$ for every block. Scalar blocks give $m=2$. For $m\ge3$, include $P$ and infinitely many scalar blocks. This realizes exponent one by the dimension bound. For any desired $2\le j\le r(m)$ include also all $Y_{j,n}$, $n\ge2$. The one-vertex number stays $m$. Each of these new blocks has testing number at most $A_{2j+2}(q)=O_j(q^j)$. For sufficiently large $q$ take $n=\lfloor q/(8(j-1))\rfloor$ and $t=q-4n(j-1)+1$ in the lower bound. The finitely many smaller $q$ are covered by decreasing the lower constant.

Apply Lemma~\ref{lem:sums}. Every block norm lies between the supremum norm and $2/L$ times that norm. Thus listing the coordinates consecutively gives the required equivalent norms on $c_0$ and $\ell_\infty$. The latter is the dual of the $\ell_1$-sum of the block duals. In particular the entire target is fixed before $q$ is chosen.
\end{proof}

For instance, the path block for $m=6$ together with scalar blocks gives linear growth on $c_0$. Adding all $Y_{2,n}$ gives quadratic growth with the same one-vertex number. Either renorming can be made arbitrarily close to the original norm, for which $h_{c_0}(q)=2$.

\section{From star tests to measures on directions}\label{s:measure}

The finite-dimensional proof used compactness after imposing a basis of dual inequalities. In infinite dimension a separating edge functional may require a continuous distribution of extreme directions. Furthermore the same edge has to carry the same distribution at both ends. We first arrange this compatibility. In Section~\ref{s:integration} we show that a strict violation then has a finite witness.

\subsection{Reduction to separable targets}
Suppose $\bh_Y(1)\le m$. Every separable subspace lies in a closed separable subspace $Z$ with $\bh_Z(1)\le m$. To see this, begin with its closure, adjoining a nonzero vector if necessary. At each stage choose a countable dense set, retaining all previous choices. For every finite list from this set and all positive rational radii, adjoin a sequence of centers in $Y$ approaching the optimal stretch of the star. Take the closed linear span and repeat. Let $Z$ be the closure of the increasing union.

Star infima in $Z$ and $Y$ agree on the union of the chosen data and hence everywhere on $Z$. For fixed radii the change is at most the largest displacement of the centers of the balls divided by the least radius. Small relative changes in the radii give multiplicative bounds tending to one. This proves the assertion by the reduction to stars.

If $L_B$ exceeds the maximum of the test infima at the asserted test size, choose the initial separable subspace to contain the boundary values and the images of approximating extensions for each of the finitely many small tests. The small-test infima are unchanged and the full infimum cannot decrease in $Z$. The strict gap persists. We prove the bound for any upper bound $m$ on the one-vertex number, using $q+2$ when $m=3$. Thus we may now suppose that $Y$ is separable.

\subsection{Decomposing a marked distribution}
Give $K=B_{Y^*}$ its compact metrizable \wstar{} topology. The set $D=\ext K$ is Borel. Indeed its complement is the union over $n$ of the compact sets of midpoints of pairs in $K$ at distance at least $1/n$ in a compatible metric. A mark belongs to a finite discrete set $I$. The barycenter of a distribution on $I\times K$ ignores the mark and is defined by integrating evaluations on $Y$.

\begin{theorem}[Marked zero barycenters]\label{th:marked}
For separable $Y$ and $m\ge2$, $\bh_Y(1)\le m$ if and only if the following holds for every finite $I$. Each probability $\nu$ on $I\times D$ of barycenter zero is the mean of random probabilities
\begin{equation}\label{eq:marked}
 \xi=\sum_{i=1}^m t_i\delta_{(j_i,\phi_i)},\qquad
 t_i\ge0,\quad\sum_i t_i=1,\quad \sum_i t_i\phi_i=0,\quad \E\xi=\nu .
\end{equation}
The last equality holds on all Borel sets, so it preserves the joint law of the marks and the directions.
\end{theorem}
\begin{proof}
Suppose first that the star bound holds. Partition $I\times D$ into finitely many Borel cells, separating marks and making the directional diameter at most $1/n$. For each positive-mass cell $A$ put
\[
             p_A=\nu(A),\qquad g_A=\int_A\phi\,d\nu(j,\phi).
\]
Then $\sum_A g_A=0$ and $\|g_A\|\le p_A$. Apply \eqref{eq:rows} to the tuple $(g_A)_A$. For each nonzero entry $g_{aA}$ place mass $\|g_{aA}\|$ at direction $g_{aA}/\|g_{aA}\|$ with the mark of $A$. Each nonempty row, normalized by its total mass, is a probability of barycenter zero with at most $m$ atoms. Give that row probability equal to its mass. For each positive remainder add a one-point row at direction zero with the mark of $A$ and probability $p_A-\|g_A\|$. The total probability is one. For now the new directions lie in $K$.

Couple the new masses from each cell with the conditional law of the old marked point on that cell. Write $(j,\phi,\psi)$ for the common mark and the old and new directions. For $y\in Y$ and $a$ continuous on $I\times K$,
\begin{equation}\label{eq:coupling}
              \E\big[a(j,\phi)(\psi(y)-\phi(y))\big]\longrightarrow0 .
\end{equation}
In fact the expectation vanishes for functions constant on each cell by the column sums. Uniform continuity gives the claim.

Write $\xi_n$ for the random row probability. The new marked point has law $\E\xi_n$. More explicitly, for every continuous $g$ on $I\times K$ we have
\[
 \E g(j,\psi)=\E\int g\,d\xi_n
              =\E\sum_{i=1}^m t_i g(j_i,\phi_i).
\]
The rightmost integrand is continuous on the product of the weight simplex and $(I\times K)^m$. Hence this identity passes to a joint subsequential limit of the two laws.

Such a subsequence exists by compact metrizability, padding tuples with zero weights. The zero-barycenter requirement on tuples is closed. In the limiting coupling, \eqref{eq:coupling} implies that the conditional barycenter of $\psi$ given $(j,\phi)$ equals $\phi$. Use regular conditional laws~\cite[Chapter~8]{kall}, first on a countable dense subset of $Y$, then on all of $Y$ by continuity. The old direction is extreme almost surely. A probability with an extreme barycenter is concentrated there, since any nonconstant evaluation could split it into two parts with different means. A countable family of evaluations separates points here. Thus $\psi=\phi$ almost surely. The mean measure of the limiting tuples is $\nu$, by testing continuous functions. All positive-weight entries therefore belong to $I\times D$ almost surely. Zero-weight entries may be filled arbitrarily.

Conversely let $\sum_i g_i=0$ and $M=\sum_i\|g_i\|>0$. Use the metrizable Choquet theorem~\cite{phelps} to represent each nonzero $g_i/\|g_i\|$ by a probability on $D$, give it mark $i$ and mass $\|g_i\|/M$. Apply \eqref{eq:marked}. Group the tuples by their set $S$ of positive-weight marks. For each $S,i$ let $g_{Si}$ be $M$ times the expected contribution of mark $i$ times the indicator of this group. Each row sums to zero and uses at most $m$ columns. Also $\sum_S g_{Si}=g_i$ and $\sum_S\|g_{Si}\|\le\|g_i\|$. The triangle inequality gives equality. Apply Lemma~\ref{lem:star}.
\end{proof}

\subsection{A separating probability with conserved moments}
Suppose $L_B>1$. A directly violated boundary edge gives the required two-value witness. For the remainder assume there is no such edge and delete all boundary-to-boundary edges. The full infimum stays above one, since the deleted costs are fixed and at most one. Infima of partial tests can only decrease, so a strict obstruction found after deletion persists in the original graph. Write $X=E\times K$, and for $x=(e,\phi)$ put
\begin{equation}\label{eq:cost}
 a_v(x)=\sigma_{ve}\quad(v\in Q),\qquad
 b(x)=\ell_e-\sum_{w\in B}\sigma_{we}\phi(f(w)).
\end{equation}
Let $\cP(X)$ be the probability measures on $X$ with the weak topology. Define its compact metrizable convex subset
\begin{equation}\label{eq:omega}
 \mathcal M=\left\{\mu\in\cP(X):
           \int a_v(e,\phi)\phi\,d\mu=0\quad(v\in Q)\right\}.
\end{equation}
All moment equations are tested on $Y$ and hence are closed.

\begin{lemma}\label{lem:neg}
There is an extreme point $\mu$ of $\mathcal M$ with $\mu(E\times D)=1$ and $\int b\,d\mu<0$. For each $v\in Q$ this same $\mu$ is the mean of random probabilities on at most $m$ points of $E\times D$ satisfying the moment equation at $v$ individually.
\end{lemma}
\begin{proof}
By \eqref{eq:support} choose $g\in P_G$ with
\[
        \sum_e\ell_e\|g_e\|-\sum_{w\in B}(\dv g)_w(f(w))<0 .
\]
Represent each $g_e$ by a measure on $D$ of mass $\|g_e\|$, using Choquet, and mark it by $e$. Normalize the sum by $\sum_e\|g_e\|$. This gives $\mu_0\in\mathcal M$ concentrated on $E\times D$ with negative integral. Apply Choquet once more, now to $\mu_0$ in $\mathcal M$. The average of the representing extreme probabilities equals $\mu_0$ as a measure, by equality on continuous functions. Consequently almost every one is concentrated on $E\times D$, even though that set need not be closed. Choose one with negative integral.

Fix $v$. On incident edges replace $\phi$ by $a_v\phi$, normalize this portion if nonzero and apply Theorem~\ref{th:marked} with the edge as mark. Undo the signs and weight by the incident mass. On nonincident edges use the point masses themselves. The mean is exactly $\mu$ for every $v$. The laws on tuples can depend on $v$.
\end{proof}

\section{Why an extreme obstruction has finite support}\label{s:integration}

Winkler~\cite{winkler} studies extreme points for finitely many generalized moment conditions. In \eqref{eq:omega} the number of scalar moment equations may be infinite. We will first show that the particular extreme probability obtained above has finite support. Only finiteness is needed at this step. The count of boundary values will come from Lemma~\ref{lem:witness}.

\subsection{Distinguishing components measurably}
Let $Z$ be a $\sigma$-compact metric space and $u:Z\to\mathcal H\setminus\{0\}$ continuous, where $\mathcal H$ is a separable real Hilbert space. Regard $Z$ as labels, and assume a uniform finite bound on circuit lengths. Spans in this argument consist of finite linear combinations.

\begin{lemma}\label{lem:code}
There is a Borel map from $Z$ into a separable metric space whose fibers are exactly the components of the labeled family $u$. We call its values component codes.
\end{lemma}
\begin{proof}
A component of rank one is specified by its pair of unit vectors. For a component of higher rank let $c\ge3$ be its largest circuit length and let $\mathcal U$ consist of the spans of its circuits of length $c$. These spaces meet pairwise in a nonzero vector. Otherwise contraction by one of them leaves a length-$c$ circuit in the other, contradicting Lemma~\ref{lem:contract}.

\lead{An invariant compact set}
Let $d$ be the least dimension of a subspace meeting every $U\in\mathcal U$ nontrivially. Any member of $\mathcal U$ works, so $1\le d\le c-1$. Denote the corresponding minimum for a nonempty finite list $F$ from $\mathcal U$ by $d_F$. Then
\[
                         d=\max_F d_F .
\]
Indeed the existence of a subspace of dimension at most $h$ amounts to choosing a unit vector from each $U$ with joint rank at most $h$. The product of the unit spheres is compact. The rank condition is closed, by the Gram determinants on $(h+1)$-tuples. The finite intersection property proves the equality.

Fix $F_0$ with $d_{F_0}=d$. Every minimum meeting subspace for the full family is contained in $\sum_{U\in F_0}U$, since its unit witnesses for $F_0$ already span it. For $d_F=d$ let $K_F$ be the union of the unit spheres of all minimum meeting subspaces for $F$. This is compact by the same containment for $F$ and compactness of the finite-dimensional Grassmannian. Write $K_*$ for the corresponding set for the full family. Then
\begin{equation}\label{eq:dist}
 K_*=\bigcap_{F:\ d_F=d}K_F,\qquad
 \dist(z,K_*)=\sup_{F:\ d_F=d}\dist(z,K_F).
\end{equation}
For the first identity, require a $d$-plane in $\sum_{U\in F_0}U$ to contain a given vector of the intersection and meet all the $U$. Any finite list of requirements is met by adjoining it to $F_0$. Compactness gives the plane. For the second identity the lists containing $F_0$ give a downward directed family of compact subsets of $K_{F_0}$, cofinal for the intersection.

Record $c,d$ and the distances to $K_*$ from a fixed countable dense sequence in $\mathcal H$. For rank one use a separate type and distances to its pair of unit vectors. These data distinguish the components. The distances determine a nonempty compact set of unit vectors in the algebraic span of the component, and different component spans intersect only at zero.

\lead{Borel dependence on the starting label}
We give the details because a component need not be countable. Existence of a circuit of specified length in the component of a label has finite witnesses, consisting of the circuit and a chain joining it to that label. For each fixed list of lengths and pattern of shared labels, all rank tests and equalities or inequalities of labels are finite combinations of open and closed conditions on a finite product of $Z$. Such sets are $\sigma$-compact, as relatively open subsets of compact metric spaces are $\sigma$-compact. Projections are therefore $\sigma$-compact too. Taking countable unions proves Borel measurability of the largest length $c$, with a separate case if no circuit of length at least three occurs.

For fixed $c$, use finitely many such witnesses at once to specify the list $F$. Partition the parameters by ranks and choices of first independent sublists spanning the individual spaces and their sum. On each of these finitely many locally closed pieces, Gram--Schmidt gives continuous coordinates in a fixed Euclidean space. The condition $d_F\le h$ is closed there, since one can quantify over a compact Grassmannian and incidence is closed. If $h$ exceeds the ambient dimension the condition is automatic. On $d_F=d$ the condition $\dist(z,K_F)\le t$ is likewise closed relative to the piece with that value of $d_F$, by adding a unit vector in the trial plane and using its ambient distance to $z$. Thus finite witnesses for $d_F\ge h$, or for $d_F=d$ and $\dist(z,K_F)>t$, form $\sigma$-compact sets. Project, take countable unions over witness patterns, and then restrict to the already determined levels of $c$ and $d$ in turn. This proves that $d$ and every distance in \eqref{eq:dist} are Borel. In rank one normalization is continuous. The countable data give the required map.
\end{proof}

\subsection{Finite support by perturbing masses}
We now use Lemma~\ref{lem:code} to pass from finite relations at individual vertices to a common finite set of directions. The key point is that an extreme measure permits very few disjoint sets on which all the residual moments lie in a fixed finite-dimensional subspace.

Choose a dense sequence $(y_i)$ in the unit ball of $Y$. The linear injection
\[
        J:Y^*\to\ell_2,\qquad J\phi=(2^{-i}\phi(y_i))_{i\ge1}
\]
is continuous from $K$ with its \wstar{} topology to the norm topology. Put $u(e,\phi)=J\phi$. The moment equations in \eqref{eq:omega} are equivalent to $\int a_v u\,d\mu=0$ by density. All integrals with values in $\ell_2$ here are of bounded Borel functions. On $E\times D$ the circuit lengths of $u$ are at most $m$ by Proposition~\ref{prop:star}, since repeated labels add only parallel pairs.

\begin{proposition}\label{prop:atomic}
The extreme measure $\mu$ of Lemma~\ref{lem:neg} is concentrated on a finite set.
\end{proposition}
\begin{proof}
For each free vertex $v$ fix a random finite probability $\xi_v$ as in Lemma~\ref{lem:neg}. Thus
\[
                 \E\xi_v=\mu,\qquad \int a_v u\,d\xi_v=0
                      \quad\text{almost surely}.
\]
Any $\mu$-null Borel set is also $\xi_v$-null almost surely. We may therefore discard such sets at each of the finitely many steps of the argument.

\lead{A bound on disjoint pieces}
Suppose $W\subset\ell_2$ is finite dimensional and $A_i$ are disjoint Borel sets of positive mass for which
\[
                        \int_{A_i}a_v u\,d\mu\in W\quad(v\in Q).
\]
There are at most $1+|Q|\dim W$ of them. Otherwise a finite subcollection gives a nontrivial linear dependence, with coefficients $\alpha_i$, among the vectors
\[
              \biggl(\mu(A_i),\Bigl(\int_{A_i}a_v u\,d\mu\Bigr)_{v\in Q}\biggr)
                           \in\R\oplus W^Q .
\]
For small $\delta>0$ the densities $1\pm\delta\sum_i\alpha_i\mathbf 1_{A_i}$ relative to $\mu$ give distinct probabilities in $\mathcal M$ with average $\mu$. This contradicts extremality.

\lead{Reducing the circuit length}
Work on a positive-mass Borel piece $A$ with a finite-dimensional $W$ such that, almost surely for every $v$,
\begin{equation}\label{eq:invariant}
                       \int_A a_v u\,d\xi_v\in W .
\end{equation}
Initially $A=E\times D$ and $W=\{0\}$. By regularity we can take a $\sigma$-compact subset of $A$ of full relative mass. Discard the null remainder before computing the components on this subset. Write $u'=P_{W^\perp}u$ there. Separate its zero set and apply Lemma~\ref{lem:code} to the remaining $\sigma$-compact set. At the initial step the circuit bound is $m$. At subsequent steps the bound follows from the contraction below.

For any Borel set of component codes, let $A'$ be its inverse image in this piece, treating zero as a separate code. Equation~\eqref{eq:invariant} holds also on $A'$. Indeed, projected onto $W^\perp$, the original equation is a \emph{finite} relation in each sample. Its terms in any union of components sum to zero by directness of the spans. For each sample supported on the chosen full-measure pieces this conclusion holds simultaneously for every union. It requires no intersection of uncountably many probability-one events. Taking expectations gives the same membership in $W$ for the integral against $\mu$.

The pushforward of the restricted measure on $A$ under the component map is therefore concentrated on at most $1+|Q|\dim W$ points. Otherwise one could choose more disjoint positive-mass Borel sets of codes, using disjoint neighborhoods of distinct support points, and contradict the preceding bound. This leaves only finitely many positive-mass fibers.

On the zero fiber all directions are in $W$. On a rank-one fiber they lie in $W$ plus a line. For a higher-rank fiber choose a longest circuit of the projected family in that component, and let $U$ be its span. On this fiber replace $W$ by $W\oplus U$. Condition~\eqref{eq:invariant} is preserved, and projecting to the new orthogonal complement implements contraction by $U$. Lemma~\ref{lem:contract} strictly reduces the bound on nonzero circuit lengths. Restricting to a full-mass subset cannot create a longer circuit.

Repeat on each such fiber. The depth is bounded by the initial circuit length bound and there are finitely many children at each step. Only finitely many full-measure restrictions have therefore been made. Consequently almost all directions lie in a finite sum $W_{\rm fin}$ of finite-dimensional spaces. Apply the disjoint-piece bound once more, now to arbitrary disjoint positive-mass Borel sets with $W=W_{\rm fin}$. This proves finite support.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:uniform}]
For the finite support of $\mu$, no map can satisfy all the corresponding directional inequalities \eqref{eq:finite} with the prescribed boundary values. Otherwise multiply the oriented inequalities by the atom masses and sum. The free terms cancel by \eqref{eq:omega}, giving $\int b\,d\mu\ge0$. Take the finite family of directions occurring in the support and impose both signs on all edges. Lemma~\ref{lem:witness} gives a contradiction on at most $A_m(q)$ boundary values, or $q+2$ when $m=3$. It persists for slightly enlarged lengths, so the infimum on this test exceeds one. A directly violated boundary edge already has this property.

Scaling at any positive threshold strictly between the two sides of \eqref{eq:inf} rules out a gap, including when the smaller side is zero. The separable reduction, Proposition~\ref{prop:linear} and the endpoint and attainment arguments of Section~\ref{s:dual} give all assertions.
\end{proof}

\section{The role of the one-vertex hypothesis}\label{s:geometry}

\subsection{A restriction on the dual}
\begin{proposition}\label{prop:ellone}
Suppose $Y$ is infinite dimensional and $m=\bh_Y(1)<\infty$. There are $\phi_i\in\ext B_{Y^*}$ such that for all finitely supported real sequences
\begin{equation}\label{eq:ellone}
 \frac{1}{2^{m-1}-1}\sum_i|a_i|
  \ \le\ \Big\|\sum_i a_i\phi_i\Big\|
  \ \le\ \sum_i|a_i|.
\end{equation}
In particular $Y^*$ contains a closed isomorphic copy of $\ell_1$. No infinite-dimensional reflexive space has finite one-vertex testing number.
\end{proposition}
\begin{proof}
Inductively take a unit vector $x_j$ annihilated by the previously chosen functionals, and an extreme point $\phi_j$ of the nonempty compact face $\{\phi\in B_{Y^*}:\phi(x_j)=1\}$. This is an extreme point of the ball. For $z=\sum a_i\phi_i$ with last index $j$, evaluation at $x_j$ gives $|a_j|\le\|z\|$. Removing that term leaves norm at most $2\|z\|$. Induction for $t$ terms yields $\sum|a_i|\le(2^t-1)\|z\|$.

Apply \eqref{eq:rows} to the columns $a_i\phi_i$ and $-z$. Every original column splits along its own ray. Independence forces every nonzero row to use the last column. Each row thus uses at most $m-1$ original directions. Apply the preceding estimate on each row and sum, using norm additivity in every column. This proves \eqref{eq:ellone}. Completion gives the closed copy. A closed subspace of a reflexive dual would be reflexive.
\end{proof}

\begin{corollary}\label{cor:quotient}
Under the hypotheses of Proposition~\ref{prop:ellone}, $Y$ admits finite-dimensional quotients uniformly isomorphic to $\ell_\infty^n$ for all $n$. If $Y$ is separable, it also has a quotient isomorphic to $c_0$.
\end{corollary}
\begin{proof}
Set $C=2^{m-1}-1$. The map $y\mapsto(\phi_i(y))_{i=1}^n$ is onto by independence. Its adjoint is bounded below by $1/C$ by \eqref{eq:ellone}, so the induced map on the quotient has distortion at most $C$.

The qualitative assertion about $c_0$ also follows from Johnson and Rosenthal~\cite[Theorem~IV.3(a)]{jr}. We record the explicit map and bound. For separable $Y$ take a \wstar{} convergent subsequence $(\psi_j)$ of the $\phi_i$ and set
\[
                Qy=\left((\psi_{2j}(y)-\psi_{2j-1}(y))/2\right)_{j\ge1}.
\]
Then $Q$ maps into $c_0$, has norm at most one, and $\|Q^*a\|\ge\|a\|_1/C$ for $a\in\ell_1$ by \eqref{eq:ellone}. Separation implies that the closure of $Q(B_Y)$ contains $C^{-1}B_{c_0}$. To lift $z\in c_0$, first approximate it to within $\|z\|/2$ using a vector of norm at most $C\|z\|$. Repeating on the residual gives a convergent series in $Y$ whose image is $z$.
\end{proof}

In particular, $Y$ cannot have Rademacher type $p>1$. Use the quotient onto $\ell_\infty^{2^n}$ indexed by sign vectors $\omega\in\{-1,1\}^n$. Lift the $n$ vectors $(\omega_i)_\omega$ to vectors $y_i$ of norms at most $2C$. For any signs $\epsilon_i$ the coordinate indexed by $\epsilon$ gives $\|\sum_i\epsilon_i y_i\|\ge n$. Type $p$ would bound the $L^p$ norm over random signs by a constant times $2C n^{1/p}$, which is impossible for large $n$.

\subsection{Finite circuits alone can miss every large obstruction}
The assumption of finiteness in Proposition~\ref{prop:star} cannot be omitted. Consider
\[
 Y=\left\{f\in C[0,1]:\int_0^1 f(t)\,dt=0\right\}
\]
with the supremum norm. Every extreme point of the dual ball is among the signed restricted evaluations. This compact set is norming, so its closed convex hull in the \wstar{} topology is the ball. Every point of the ball is a barycenter on the compact set, and an extreme barycenter forces concentration at that point. Conversely, each evaluation is \wstar{} exposed. For $t\in[0,1]$ let $w_t(s)=(1-4|s-t|)_+$ and $\alpha=\int_0^1 w_t\le1/4$. The function $(w_t-\alpha)/(1-\alpha)$ belongs to the unit ball of $Y$ and attains absolute value one only at $t$, with positive sign. Its unique maximizer among signed evaluations is evaluation at $t$, hence also among their barycenters. Negating gives the opposite direction.

Evaluations at distinct points are linearly independent on $Y$, since a finite atomic measure annihilating $Y$ would have to be a multiple of Lebesgue measure. Thus all circuits have length two. Yet the law of evaluation at a uniform point of $[0,1]$ has barycenter zero. It cannot be an average of finitely supported zero-barycenter probabilities, since each such probability in the average would almost surely have to use only positive evaluations. Theorem~\ref{th:marked} already implies that $\bh_Y(1)=\infty$. The following stars give a uniform numerical gap.

\Needspace{8\baselineskip}Fix an integer $k\ge2$ and put $N=2k$. On each of the $N$ equal subintervals take a continuous trapezoid $u_i$ equal to one on the middle half, zero outside that interval and at its endpoints, and linear on the two remaining quarters. Put $c=3/(4N)$, so that $x_i=u_i-c\in Y$. For a nonempty set $S$ of at most $k$ indices, the functions
\[
                \max_{i\in S}u_i-c-1/2
                  \quad\text{and}\quad -c+1/2
\]
are pointwise ordered and have integrals of opposite signs. A convex combination with integral zero is within $1/2$ of every $x_i$ in $S$. But a center of radius $R$ for all the $x_i$ must dominate $\max_i u_i-c-R$. Integration gives $R\ge R_*:=3/4-c\ge9/16$. Equality is attained by $y=\max_i u_i-3/4$, since $\int y=0$ and $-R_*\le y-x_i\le1-R_*\le R_*$.

\subsection{Reproducible finite checks}
The Python 3.9+ program in the \LaTeX{} source constructs the examples of Proposition~\ref{prop:branch} at $L=101/100,3/2,199/100$. It recovers the $p$ active occurrences from the images by integer comparisons and computes the rank of the balance matrix at the free vertices.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$(s,n,t)$ & Dimension & Free vertices & Leaves & $p$ & Rank\\
\midrule
$(2,2,1)$ & 5 & 8 & 12 & 20 & 19\\
$(2,3,3)$ & 7 & 14 & 24 & 43 & 42\\
$(2,8,33)$ & 17 & 64 & 304 & 598 & 597\\
$(3,2,2)$ & 11 & 17 & 36 & 66 & 65\\
$(4,3,5)$ & 67 & 40 & 318 & 607 & 606\\
\bottomrule
\end{tabular}
\end{center}
With $C=\sum_{j=1}^{s-1}n^j$ the script checks $p=8C-2+(2t+1)n^{s-1}$ for $s\ge2$. Indeed, the branching chains have $C$ leaf occurrences and $\sum_{j=1}^{s-1}(n-1)n^{j-1}-1=n^{s-1}-2$ connecting occurrences. The four-edge paths and their leaves use $7C$, and the last chain uses $2tn^{s-1}$.

For each possible single release the program constructs the spanning-tree perturbation of Section~\ref{s:construction} and checks the new norm on every edge. With integer images and $L=a/b$, the normalized scores are multiples of $1/a$. An inactive direction has slack at least $1/a$, and a step of $1/(8ap)$ changes any score by at most $1/(2a)$. The five rows and a separate triangle chain with $t=4$, each at three values of $L$, give $2{,}100$ releases and $696{,}912$ strict edge comparisons. The four-leaf example is checked separately.

Among subsets of $\{0,1\}^4\setminus\{0\}$, rational ranks identify $26{,}082$ connected families of rank at least two. All $502{,}207$ choices of a longest circuit satisfy \eqref{eq:drop}. Other checks cover sharpness for $4\le c\le9$ and the trapezoid integrals for $2\le k\le100$. The computations check finite examples only.

\Needspace{.815\textheight}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}